\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Critical Cores in Algebraic Generation}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Rigidity and Representations of Critical Cores in Algebraic Generation},
  pdfsubject={Quotient rigidity, joint value ranks and stationary representations},
  pdfkeywords={Algebra length, critical classes, multilinear identities, convex geometry, ergodic optimization}}
\ifdefined\pdfgentounicode\pdfgentounicode=1\fi
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newcommand{\V}{\mathcal V}
\newcommand{\W}{\mathcal W}
\newcommand{\C}{\mathcal C}
\newcommand{\U}{\mathcal U}
\newcommand{\D}{\mathcal D}
\newcommand{\Pol}{\mathcal P}
\newcommand{\Fam}{\mathfrak F}
\newcommand{\Cls}{\mathfrak L}
\newcommand{\Rec}{\mathcal R}
\newcommand{\Core}{\mathfrak C}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\Id}{Id}

\DeclareMathOperator{\conv}{conv}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{\nolinkurl{#1}}}}
\begin{document}
\title{\textbf{Rigidity and Representations of Critical Cores\\ in Algebraic Generation}}
\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle
\begin{abstract}
Let \(M(B)\) be the greatest word length needed to span a
finite-dimensional algebra in a multilinear identity class from
a generating subspace of codimension at most \(B\). We study the
minimal subclasses that preserve the positive exponential growth
rate of \(M\). We recover all such classes, called cores, in two ways.
First, each core corresponds to a minimal nonempty face defined by
vanishing normalized joint ranks of polynomial values. Second, we
record which identities can be detected from successive output
directions. Every trajectory in the support of a maximizing invariant
measure has constant class record. The minimal such records are the
cores. The mean increments of the ranks under maximizing measures
determine the convex set by upward closure. A key estimate separates
two effects of adjoining identities that lower the rate. Along every
sequence optimal in rate, their values span a positive fraction of
the new directions, while the ideal they generate occupies
asymptotically all of them. The results hold over any field for
finitely many multilinear operations of arity at least two.
\end{abstract}


\section{Introduction}
Take two binary products \(\alpha,\beta\) and require that feeding the output
of either product into either slot of the other always gives zero. The chain
\[
        \alpha(e_i,e_i)=e_{i+1}\quad(0\le i<B)
\]
on a basis \(e_0,\ldots,e_B\), with every other product zero, needs
\(2^B\) occurrences of \(e_0\) to reach \(e_B\). The same is true with
the products exchanged. Thus one can set either product equal to zero
without losing any length at this budget. Setting both equal to zero
leaves length one. The individual tests miss a genuine choice between
two classes. We will recover exactly those two minimal classes in
Example~\ref{ex:two}.

\subsection{The problem}
Fix a field \(K\) and a finite signature of multilinear operations
on \(K\)-vector spaces, of arities in \(\{2,\ldots,r\}\), \(r\ge2\).
A word is an ordered rooted tree with the indicated operations
at its internal vertices. Its degree counts leaves, with repetitions.
Only positive degrees are used. No unit is supplied at degree zero.
A test \(f\) of degree \(d\ge2\) is a linear combination of words
using \(x_1,\ldots,x_d\) exactly once each in every term.
The arity is part of the test, even for a zero polynomial.
Write \(\mathcal T\) for all tests. An \emph{identity class} \(\V\)
consists of the finite-dimensional algebras satisfying a possibly
infinite list of equations \(f=0\). Its full theory \(\Id(\V)\)
throughout means its multilinear tests vanishing identically.
All subclasses considered below are identity classes over the
same field and signature. We take maxima over nonzero algebras.
Write \(\V[\Pol]\) for the class obtained by adjoining the tests in
\(\Pol\subseteq\mathcal T\), with \(\V[f]=\V[\{f\}]\).

A subspace \(S\subseteq A\) generates \(A\) if the evaluations
of words on \(S\) span \(A\). For such a pair \((A,S)\), the \emph{length} \(L(A,S)\) is the least \(d\) for which words of
degree at most \(d\) on \(S\) span \(A\). The \emph{excess}
\(b(A,S)=\dim A-\dim S\) counts the dimensions to be supplied by
products. We use base-two logarithms and integer budgets \(B\ge0\).
Put
\begin{equation}\label{eq:rate}
 M_{\V}(B)=\max_{\substack{A\in\V,\,S\text{ generates }A\\b(A,S)\le B}} L(A,S),
 \qquad F_{\V}(B)=\log_2 M_{\V}(B),\qquad
 \sigma(\V)=\lim_{B\to\infty} F_{\V}(B)/B .
\end{equation}
Existence follows in Section~\ref{sec:rigid}. A class \(\C\) is
\emph{critical} if its rate is positive and every proper identity
subclass has smaller rate. A \emph{core} of \(\V\) is a critical
\(\C\subseteq\V\) with \(\sigma(\C)=\sigma(\V)\). We ask for all
cores, including when no finite list defines them.

\subsection{Two ways to recover the cores}
A sequence in \(\V\) is \emph{optimal in rate} if its actual excess
\(B\) tends to infinity and \(\log_2 L(A,S)/B\to\sigma(\V)\).
Our two descriptions observe different parts of such models.

\begin{itemize}[leftmargin=1.5em]
\item For each finite family of tests, measure the dimension of the
joint span of its values modulo \(S\). Normalize by \(B\). The minimal
nonempty faces obtained by requiring all finite subfamilies
of a set of tests to have zero rank density recover the cores (Theorem~\ref{thm:faces}). Even the yes-or-no
question of whether each joint rank can have limiting density zero
determines all core theories and their containment topology.
\item Record each new basis direction in order of its degree.
Keep both the logarithmic increment and the theory seen by its dual
coordinate after arbitrary further products. On a compact shift built
without a prescribed class, the rate is the maximal mean increment
subject to the class constraint. At positive rate the recorded theory
is constant along every trajectory in the support of a maximizing
measure. The minimal classes so recorded are the cores
(Theorem~\ref{thm:stationary}).
\end{itemize}

The mean increases in rank recover the convex set from maximizing
measures (Proposition~\ref{prop:bridge}). Even a noncritical class
can occur as a maximizing record (Example~\ref{ex:line}).

The common constraint is a quotient inequality. A quotient retaining
a positive fraction of the excess of an optimal sequence must itself
attain the original rate. For an identity that lowers the rate,
the ideal generated by its values must therefore occupy asymptotically
all of the excess. The values themselves can occupy an arbitrarily
small positive fraction as the critical class varies
(Example~\ref{ex:periodic}).

\subsection{Related work}

We recall the finite quotient and interval bounds
\cite[Propositions 4.1 and 4.2]{LiProfiles} and the existence
and finite-join primeness of cores \cite[Theorem 4.4]{LiGrowth},
with proofs. Here we use estimates uniform in the ideal to
identify all cores from models approaching the optimal rate.

Characteristic sequences for lengths of nonassociative algebras
were developed by Guterman and Kudryavtsev~\cite{GK20,GK22}.
We use the degrees of new directions, and optimize over an identity
class at fixed excess. Minimality at a given exponent has a precedent
in the theory of codimension growth~\cite{GZ}, as does minimality
for nonnilpotency~\cite{MV}. Multilinear codimensions count independent
operations of a given degree. Here the degree needed to span an
algebra is the quantity being maximized. Jespers, Riley and
Shahada~\cite{JRS} distinguish the span of polynomial values from
the ideal they generate in associative algebras. We compare their
densities under a generation constraint.

The output quotients in Section~\ref{sec:records} use the context
method of formal tree series and syntactic algebras~\cite{BR,BK}.
Our stationary formulation belongs to the setting of ergodic
optimization~\cite{Jenkinson}. For an analogous use of supports
of maximizing measures in matrix growth see Morris~\cite{Morris}.
Our rank averages are related to rotation sets~\cite{KW}.
Here one must also compare earlier records with the last in a block.
This is the role of Lemmas~\ref{lem:terminal} and~\ref{lem:order}.

\Needspace{13\baselineskip}
\section{Quotient rigidity and the space of cores}\label{sec:rigid}

\subsection{A finite list of degrees}
Let \(U_t=U_t(A,S)\) be the span of the words of degree at most \(t\)
on \(S\), with \(U_0=0\). Passing to the length grading gives
\[
       G=\bigoplus_{t\ge1}G_t,\qquad G_t=U_t/U_{t-1}.
\]
An operation on inputs in \(U_{t_1},\ldots,U_{t_a}\) takes values in \(U_{t_1+\cdots+t_a}\).
Lowering one index lowers this bound by one, so the operations
descend. Each test on homogeneous inputs projects to the same
total degree in all its terms. Thus \(G\) inherits the identities
of \(A\), and \(G_1=S\) generates it with the same excess and length.
In any positive grading generated in degree one, the words of
degree \(d\) on the first piece span exactly the piece of degree \(d\).
In particular the last occupied degree is the length.

List the degrees of an ordered homogeneous basis above degree one as
\[
                  1=d_0<d_1\le\cdots\le d_b,\qquad b=b(A,S),
\]
using only \(d_0\) if \(b=0\). Every occupied degree above one is the sum of
at most \(r\) smaller occupied degrees. Hence \(d_j\le r d_{j-1}\)
and \(L(A,S)\le r^b\). A line with zero products is always available,
so the integer maximum in \eqref{eq:rate} exists. Write \(R=\log_2 r\).

\begin{lemma}[Intervals of a grading]\label{lem:cut}
For \(0\le i\le j\le b\) in a graded model of \(\V\),
\[
                    \log_2(d_j/d_i)\le F_{\V}(j-i).
\]
Consequently \(F_{\V}\) is subadditive and
\(\sigma(\V)=\inf_{m\ge1}F_{\V}(m)/m\).
\end{lemma}
\begin{proof}
Kill the basis directions after \(j\). They span an ideal since
each operation increases the degree of every input, even when the
cut splits a component. In the quotient enlarge the generating
space by the first \(i\) directions. Its excess is \(j-i\), and
a word of length \(t\) now has old degrees at most \(td_i\).
Reaching \(d_j\) gives the inequality. For an extremizer at
\(a+c\) cut at \(\min(a,b)\) and apply the estimate to both
intervals. This gives \(F_{\V}(a+c)\le F_{\V}(a)+F_{\V}(c)\).
Division of a general budget by \(m\), with remainder bounded by
\(m-1\), gives the limit formula.
\end{proof}

In particular, if \(\sigma=\sigma(\V)>0\), a maximizer at budget
\(B\to\infty\) has actual excess \(b\) with \(b/B\to1\).
Indeed \(F_{\V}(B)=F_{\V}(b)\), so \(b\to\infty\), and both rate
ratios tend to the same positive number.

\subsection{How much length survives a quotient?}
An ideal is a subspace that absorbs every operation in each slot,
with the other inputs arbitrary. For an ideal \(I\) put
\[
     d_S(I)=\dim((I+S)/S)=\dim I-\dim(I\cap S),\quad Q=A/I,\quad \bar S=(S+I)/I.
\]
Thus \(b(Q,\bar S)=b(A,S)-d_S(I)\). For inequalities we assign the
zero quotient length one and excess zero.

\begin{theorem}[Quotient rigidity]\label{thm:rigid}
For any generated model of \(\V\) and any ideal \(I\),
\begin{equation}\label{eq:amp}
        L(A,S)\le L(Q,\bar S)\,M_{\V}\bigl(d_S(I)\bigr).
\end{equation}
Suppose \((A_n,S_n)\) is optimal in rate, with excess \(B_n\) and
\(\sigma(\V)=\sigma>0\). For any ideals \(I_n\), put
\(b_n=B_n-d_{S_n}(I_n)\). Then
\begin{equation}\label{eq:local}
             \log_2 L(Q_n,\bar S_n)=\sigma b_n+o(B_n)
\end{equation}
uniformly in the ideals. In particular a positive lower bound on
\(b_n/B_n\) gives convergence to \(\sigma\) after division by \(b_n\).
If all \(Q_n\) lie in a fixed class of smaller rate, then \(b_n=o(B_n)\).
\end{theorem}
\begin{proof}
Put \(t=L(Q,\bar S)\). Since \(U_t+I=A\) and \(S\subseteq U_t\),
the excess of \(U_t\) in \(A\) is at most \(d_S(I)\).
Expanding the inputs of any word on \(U_t\) in words on \(S\)
multiplies its degree by at most \(t\), proving \eqref{eq:amp}.

Let \(\omega_{\V}(B)=\max_{0\le u\le B}(F_{\V}(u)-\sigma u)\).
The limit formula implies \(0\le \omega_{\V}(B)=o(B)\), by separating
a fixed finite initial range from larger \(u\). Abbreviate
\(L_n=L(A_n,S_n)\). Then
\[
 \log_2 L_n-\sigma B_n-\omega_{\V}(B_n)
 \le \log_2 L(Q_n,\bar S_n)-\sigma b_n\le \omega_{\V}(B_n),
\]
using \eqref{eq:amp} on the left and \(Q_n\in\V\) on the right.
If \(b_n/B_n\) were bounded away from zero along a subsequence,
the quotient rate on it would be \(\sigma\), impossible for a
fixed smaller-rate class.
\end{proof}

For a collection \(\Pol\) let \(D_{\Pol}(A)\) be the span of all
values of its tests on arbitrary elements of \(A\). Write
\(I_{\Pol}(A)\) for the ideal generated by this span. We omit braces
for one test. Both spaces are graded and have zero first piece in
a positive grading generated in degree one. This follows by expanding
all inputs into homogeneous components.

\begin{corollary}\label{cor:ideal}
If \(\sigma(\V[\Pol])<\sigma(\V)\), then on every sequence optimal
in rate,
\[
                     d_{S_n}(I_{\Pol}(A_n))/B_n\longrightarrow1 .
\]
A positive-rate class is critical exactly when this holds for every
single test outside its theory.
\end{corollary}
\begin{proof}
Quotient by \(I_{\Pol}(A_n)\) and apply Theorem~\ref{thm:rigid}.
Conversely a proper subclass of equal rate admits an optimal sequence
on which some nonidentity of the parent vanishes identically.
\end{proof}

\subsection{Two topologies}
Let \(\Cls\) be the set of all identity classes. We distinguish
the topology on \(\Cls\) that tests truth and falsity from the
topology on cores that tests only containment.

\begin{lemma}\label{lem:compact}
In the product topology of the truth values
\(\mathbf1_{\{f\in\Id(\U)\}}\), \(f\in\mathcal T\), the space
\(\Cls\) is compact Hausdorff. Inclusion is closed. Both
\(\U\mapsto F_\U(m)\) for fixed \(m\) and \(\U\mapsto\sigma(\U)\)
are upper semicontinuous.
\end{lemma}
\begin{proof}
Every degree-\(d\) consequence of a list of identities follows
from a finite sublist. From the list choose a basis of its span
in each degree through \(d\). Suppose a test \(f\) of degree \(d\)
fails at \(a_1,\ldots,a_d\) in an algebra \(A\) satisfying those
basis identities. Form
\(\bigoplus_{k=1}^d At^k\), applying each operation to the
coefficients and adding exponents, with terms above \(d\) set
to zero. The subalgebra generated by the \(a_i t\) is finite
dimensional, since only words of degree at most \(d\) contribute.
It satisfies the low-degree identities by multilinearity and
all higher ones by truncation, yet \(f\) has nonzero value
\(f(a_1,\ldots,a_d)t^d\). This proves the claim. It also shows
that allowing arbitrary-dimensional algebras does not change
multilinear consequences.
Thus a set of truth values failing closure under consequence fails
a finite test. The space is closed in a product of two-point spaces.
Inclusion is the reverse of containment of theories.

In each degree through \(r^m\), choose a basis of the identity
space of \(\U\). Requiring those finitely many identities of another
class bounds its \(F(m)\) by \(F_\U(m)\). Indeed, pass any model
at that budget to its length grading. Tests of higher degree
automatically vanish there. This proves upper semicontinuity.
Take the infimum in Lemma~\ref{lem:cut} for the rate.
\end{proof}

\begin{proposition}[Containment topology]\label{prop:top}
For \(\sigma(\V)=\sigma>0\) the set \(\Core(\V)\) of cores is
nonempty. The sets
\[
       Z_\V(\W)=\{\C\in\Core(\V):\C\subseteq\W\},
          \qquad \W\subseteq\V ,
\]
are the closed sets of a compact \(T_1\) topology on \(\Core(\V)\).
Arbitrary intersections correspond to intersections of classes,
and finite unions to their joins, where the join is defined by
the common identities. Moreover \(Z_\V(\W)\ne\varnothing\) exactly
when \(\sigma(\W)=\sigma\).
\end{proposition}
\begin{proof}
The same-rate subclasses of \(\V\) form a compact space by
Lemma~\ref{lem:compact}. For a chain among them, the closed
conditions of lying below each member have the finite intersection
property in this space. Zorn's lemma therefore gives a minimal member.
The same reasoning works below any same-rate subclass. It also
proves compactness for the asserted closed sets. Indeed, first
find a same-rate subclass satisfying all containment conditions,
then a core inside it. Singletons are closed by minimality.

It remains to prove the finite union assertion. Suppose
\(\C\subseteq\U\vee\W\) is a core contained in neither constituent.
Choose \(f\in\Id(\U)\) and \(h\in\Id(\W)\) both failing in \(\C\).
In a graded \(\C\)-model, an operation vanishes if two distinct
inputs belong respectively to \(I_f\) and \(I_h\). Expand such
inputs as sums of terms containing a value of the indicated test.
Use disjoint variable lists for the two tests and fresh variables
for each remaining leaf. Each resulting expression
is an identity of both constituents. This argument also applies
when \(f\) and \(h\) have different degrees.

Take graded models optimal in rate in \(\C\), with excess \(B\).
Then \(J=I_f\cap I_h\) has dimension \(B-o(B)\) by
Corollary~\ref{cor:ideal}. The last degree \(m\) of the quotient by
\(J\) is at most \(r^{o(B)}\). In a nonzero top word, any subtree
of degree greater than \(m\) has value in \(J\). No vertex can
have two such children. These large subtrees therefore lie on
one path of at most \(B\) internal vertices. Contract the maximal subtrees of degree
at most \(m\). The resulting tree has at most \(B\) internal
vertices, hence at most \(1+(r-1)B\) leaves. Each contracted
subtree contributes at most \(m\) original leaves, so the length
is at most \((1+(r-1)B)m\). This contradicts positive rate. The binary
union formula follows, hence the finite one. The zero-product
class and \(\V\) give the empty and full closed sets.
\end{proof}

The truth-value topology restricted to the cores is finer than the
containment topology. We do not require them to agree.

\section{Ranks of values and penalties}\label{sec:ranks}
We now measure values before closing under arbitrary products. Put
\[
     s_\Pol(A,S)=\dim((D_\Pol(A)+S)/S).
\]
We abbreviate \(s_{\{f\}}\) to \(s_f\). This is one joint rank, so common directions of several tests
are counted only once. We first obtain an explicit lower bound
for this rank. We then impose several such costs simultaneously.

\begin{lemma}[Ranks under grading and cutting]\label{lem:rankcut}
For the length grading \(G\) of \((A,S)\),
\(\dim D_\Pol(G)\le s_\Pol(A,S)\) for every \(\Pol\).
In the construction of Lemma~\ref{lem:cut}, the rank modulo
the enlarged generating space equals the dimension of the
coordinate projection of \(D_\Pol(G)\) onto positions \((i,j]\).
Passing to the new length grading can only decrease this rank.
\end{lemma}
\begin{proof}
Filter \(D_\Pol(A)\) by \(D_\Pol(A)\cap U_t\). A homogeneous
evaluation in \(G\) is the image of an evaluation on filtered lifts
at the sum of the input degrees. Thus \(D_\Pol(G)\) is contained
in the induced graded space above degree one. That part has
dimension \(\dim D_\Pol(A)-\dim(D_\Pol(A)\cap S)\).
For the interval assertion, evaluation on arbitrary inputs commutes
with surjective homomorphisms. Killing the suffix and then factoring
out the prefix as a vector space gives exactly the indicated projection.
Apply the first assertion once more.
\end{proof}

\begin{theorem}[Value density]\label{thm:density}
Let \(\W=\V[\Pol]\), \(\sigma=\sigma(\V)\) and \(\tau=\sigma(\W)\).
For every generated pair in \(\V\) of excess \(B\), there are integers
\(0\le t\le s_\Pol(A,S)\), \(b_0,\ldots,b_t\ge0\), with
\(\sum b_i=B-t\), such that
\begin{equation}\label{eq:product}
                L(A,S)\le r^t\prod_{i=0}^t M_\W(b_i).
\end{equation}
For \(m\ge1\) put \(\rho_m=F_\W(m)/m\) and
\(C_m=\max_{0\le j<m}(F_\W(j)-\rho_m j)\). If \(\tau<\sigma\),
then along every sequence optimal in rate in \(\V\),
\begin{equation}\label{eq:positive}
       \liminf\frac{s_\Pol(A,S)}{B}
       \ge \frac{\sigma-\rho_m}{R-\rho_m+C_m}>0
                \qquad(\rho_m<\sigma).
\end{equation}
Such an \(m\) exists. If \(\tau=\sigma>0\) there is an optimal
sequence with zero rank.
\end{theorem}
\begin{proof}
In \(G\) adapt a homogeneous basis to \(D_\Pol(G)\) degree by degree.
Mark the \(t=\dim D_\Pol(G)\) directions belonging to its chosen basis.
The \(t+1\) intervals between marks, including the two ends, have
sizes \(b_i\), possibly zero. By Lemma~\ref{lem:rankcut}, regrading
each unmarked interval gives a model of \(\W\). Indeed its rank
is zero and all evaluations have degree at least two. Regrading preserves
length, so Lemma~\ref{lem:cut} bounds each unmarked interval's
degree ratio by \(M_\W(b_i)\), including the empty case.
Each marked position contributes a factor at most \(r\) to the product of
successive degree ratios. Telescoping gives \eqref{eq:product}.

Subadditivity gives \(F_\W(b)\le\rho_m b+C_m\) by division by \(m\).
Since \(0\le\rho_m\le R\) and \(C_m\ge0\), we obtain
\[
 \log_2 L(A,S)\le \rho_m B+C_m+(R-\rho_m+C_m)s_\Pol(A,S).
\]
Now use the infimum formula for \(\tau\). In the equal-rate case
take extremizers in \(\W\).
\end{proof}

\subsection{A single limit for many ranks}
Let \(\Fam\) be the set of nonempty finite subsets \(Q\) of
\(\mathcal T\). Let \(c=(c_Q)_{Q\in\Fam}\) have finite support
and nonnegative real entries, and let \(e_Q\) be a coordinate vector.
Define
\[
 \Phi_c(A,S)=\log_2 L(A,S)-\sum_Q c_Qs_Q(A,S),\qquad
 P_\V(B,c)=\max_{\substack{A\in\V,\,S\text{ generates }A\\ b(A,S)\le B}}
                    \Phi_c(A,S).
\]
The maximum exists because the lengths and the relevant integer ranks
take only finitely many values. It lies between \(0\) and \(RB\) and
can be attained on a length grading, by Lemma~\ref{lem:rankcut}.

\begin{theorem}[Exact subadditivity and enforcement]\label{thm:joint}
For all integer budgets \(a,b\ge0\),
\begin{equation}\label{eq:sub}
               P_\V(a+b,c)\le P_\V(a,c)+P_\V(b,c).
\end{equation}
Consequently \(p_\V(c)=\lim_{B\to\infty}P_\V(B,c)/B
=\inf_{m\ge1}P_\V(m,c)/m\). For any nonempty collection \(\Pol\),
\begin{equation}\label{eq:enforce}
 p_{\V[\Pol]}(c)=
       \inf_{\substack{Q\in\Fam,\ Q\subseteq\Pol\\ T\ge0}}
                     p_\V(c+Te_Q).
\end{equation}
\end{theorem}
\begin{proof}
Take a graded maximizer with actual excess \(l\le a+b\).
If \(l\le a\) or \(a=0\) the result is immediate. Otherwise put
\(d=d_a\) and \(j=\max\{i:d_i=d\}\). On the left keep just the
prefix through position \(a\), by quotienting as in Lemma~\ref{lem:cut}.
On the right keep the whole algebra, and enlarge the generators to
\(U=\bigoplus_{u\le d}G_u\). The left length is \(d\), and the
right length is at least \(d_l/d\) with excess \(l-j\le b\).

The key point is to include the \emph{whole} degree \(d\) on the
right, even if the cut on the left splits that degree. For each
\(Q\) put \(D=D_Q(G)\). It is graded. The left rank is at most
\(\dim(D\cap U)\) and the right rank is exactly \(\dim D-\dim(D\cap U)\).
These inequalities hold in the same basis for every \(Q\).
Thus the sum of the scores is at least the original score,
proving \eqref{eq:sub}. The limit follows as in Lemma~\ref{lem:cut}.

For \eqref{eq:enforce}, the right side is at least the left side,
by testing models of \(\V[\Pol]\). At any fixed budget \(m\ge1\)
choose from \(\Pol\), in each degree through \(r^m\), a basis of
the span of its tests of that degree. Take the finite union \(Q\),
adding a member of \(\Pol\) if it is empty. For \(T>mR\), a positive
\(s_Q\) gives a negative score, while zero score is attainable.
In a graded maximizer \(s_Q=0\) forces the tests in \(Q\) to vanish,
and all higher degrees vanish automatically. Hence
\(P_\V(m,c+Te_Q)=P_{\V[\Pol]}(m,c)\). Taking the infimum over
\(m\) proves the reverse inequality.
\end{proof}

For a small example of the cut, let \(G_1=Kx\), \(G_2=Ku+Kv\),
and take only \(\alpha(x,x)=u+v\) and \(\beta(x,x)=v\) nonzero.
The \(\alpha\)-values span one line. Projecting that line on each
side of a cut between \(u\) and \(v\) gives rank one twice.
Taking both directions as generators on the right reduces the
second rank to zero, without losing a degree increase.

\subsection{Quotients with penalties}
The quotient estimate also applies when the optimization takes
account of value ranks. There is a uniform additive error depending
only on the degrees of the tests being charged.

\begin{proposition}\label{prop:weighted}
Let \(I\) be an ideal of \(A\in\V\). Write \(D\) for the largest
degree among the tests in families with \(c_Q>0\),
or \(1\) if \(c=0\). With \(Q'=A/I\) and \(d=d_S(I)\) one has
\begin{equation}\label{eq:weighted}
 \Phi_c(A,S)\le \Phi_c(Q',\bar S)+P_\V(d,c)+\log_2 D .
\end{equation}
If models in \(\V\) satisfy \(\Phi_c(A_n,S_n)/B_n\to p_\V(c)\)
at actual excess
\(B_n\to\infty\), then for quotients of excess \(b_n\),
\[
             \Phi_c(Q'_n,\bar S_n)=p_\V(c)b_n+o(B_n).
\]
In particular, if the quotients lie in a class \(\W\) with
\(p_\W(c)<p_\V(c)\), then \(b_n=o(B_n)\).
\end{proposition}
\begin{proof}
Set \(t=L(Q',\bar S)\), \(U=U_{Dt}(A,S)\).
As in Theorem~\ref{thm:rigid}, \(b(A,U)\le d\) and
\(L(A,S)\le Dt\,L(A,U)\).
Every input in \(Q'\) lifts to \(U_t\), so evaluations of a charged
family \(Q\) lift to \(D_Q(A)\cap U\). Factoring out \(S\) and
then \(U\) gives
\[
 s_Q(Q',\bar S)\le\dim(((D_Q(A)\cap U)+S)/S)
                  =s_Q(A,S)-s_Q(A,U).
\]
This proves \eqref{eq:weighted}, with score zero for the zero quotient.
Apply the proof of \eqref{eq:local} to \(P_\V(\,\cdot\,,c)\)
and absorb the fixed \(\log_2 D\) in \(o(B_n)\).
\end{proof}

\section{The convex representation}\label{sec:convex}
Fix \(\sigma=\sigma(\V)>0\). To describe which equations can hold
together at this rate, use the product cube \(Y=[0,1]^{\Fam}\).
For a model in \(\V\) of positive excess \(B\), its profile is
\((s_Q(A,S)/B)_{Q\in\Fam}\). Let \(E_\V\) be the set of limiting
profiles at rate \(\sigma\). Explicitly, intersect over \(n\ge1\)
the closures of the sets of profiles with
\[
                  B\ge n,\qquad
        \big|\log_2 L(A,S)/B-\sigma\big|\le 1/n .
\]
These sets have nonempty nested compact closures. We use nets for
limits in arbitrary products. For \(H\subseteq Y\) write
\(\uparrow H=\{x\in Y:y\le x\text{ for some }y\in H\}\), with
coordinatewise order. Define
\[
         K_\V=\overline{\conv}\, E_\V,\qquad
         \D_\V=\uparrow K_\V.
\]
Both sets are compact and convex, since the order is closed and
the cube is compact. The upward closure keeps all lower bounds
with nonnegative weights. Its points need not themselves describe
models.

\subsection{Measuring the lower boundary}
\begin{proposition}[Slopes]\label{prop:slopes}
For every nonnegative finitely supported \(c\),
\begin{equation}\label{eq:slope}
  a_\V(c):=\lim_{h\downarrow0}\frac{\sigma-p_\V(hc)}{h}
    =\min_{x\in E_\V}c\cdot x=\min_{x\in\D_\V}c\cdot x .
\end{equation}
A point \(x\in Y\) belongs to \(\D_\V\) precisely when
\(c\cdot x\ge a_\V(c)\) for all such \(c\) with rational entries.
\end{proposition}
\begin{proof}
Take the intersection of the closures of the tails of
\[
  \left((s_Q(A,S)/B)_Q,\,\log_2 L(A,S)/B\right),
       \qquad A\in\V,\quad b(A,S)\le B,\quad B\to\infty .
\]
Here \(B\) is the allowance. Denote the resulting compact subset of
\(Y\times[0,R]\) by \(T\). Theorem~\ref{thm:joint} gives
\[
                 p_\V(c)=\max_{(x,v)\in T}(v-c\cdot x).
\]
Indeed the limiting score bounds every such expression, and a
cluster point of finite maximizers attains it. The slice \(v=\sigma\)
is \(E_\V\times\{\sigma\}\), since reaching positive rate forces
\(b(A,S)/B\to1\) by the bound \(F_\V(b(A,S))\).

If \((x_h,v_h)\) maximizes for \(hc\), comparison with this slice gives
\[
 c\cdot x_h\le(\sigma-p_\V(hc))/h
             \le\min_{x\in E_\V} c\cdot x.
\]
Every cluster point as \(h\downarrow0\) lies on the slice, since
\(0\le \sigma-v_h\le h\sum_Q c_Q\). This proves \eqref{eq:slope}.
Convexification and upward closure preserve the minimum.

If \(x\notin\D_\V\), some finite coordinate projection of \(x\)
misses the corresponding compact projection of \(\D_\V\). It also
misses the sum of that projection and the nonnegative orthant,
by upward closure in the cube. Strict separation from this closed
convex sum gives a lower bound with nonnegative coefficients, since
the sum contains the positive coordinate rays from each of its
points. Approximate the coefficients by nonnegative rationals,
preserving strict separation on the compact projected cube.
\end{proof}

\subsection{Imposing equations at the same rate}
Use \(x_f=x_{\{f\}}\). For any \(\Pol\subseteq\mathcal T\) define
\[
 H_\V(\Pol)=\{x\in\D_\V:x_Q=0
                 \text{ for every }Q\in\Fam\text{ with }Q\subseteq\Pol\}.
\]
A nonempty such set is a closed face, since each coordinate is
nonnegative. On \(K_\V\) we have
\begin{equation}\label{eq:monotone}
 x_{Q'}\le x_Q\le\sum_{f\in Q}x_f
                 \qquad(\varnothing\ne Q'\subseteq Q).
\end{equation}
These are rank inequalities preserved by convex combinations and
limits. The upward closure can raise \(x_Q\) without raising \(x_f\).
This is why the face definition explicitly includes joint coordinates.

\begin{theorem}[Localization]\label{thm:localization}
For \(\W=\V[\Pol]\), the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item \(\sigma(\W)=\sigma\).
\item \(H_\V(\Pol)\ne\varnothing\).
\item \(a_\V(e_Q)=0\) for every nonempty finite \(Q\subseteq\Pol\).
\end{enumerate}
In this case
\begin{equation}\label{eq:loc}
 \D_\W=\uparrow H_\V(\Pol),\qquad
 a_\W(c)=\min_{x\in H_\V(\Pol)}c\cdot x .
\end{equation}
For \(\Pol\ne\varnothing\) the latter minimum also equals
\(\sup_{Q\in\Fam,\,Q\subseteq\Pol,\,T\ge0}a_\V(c+Te_Q)\).
\end{theorem}
\begin{proof}
If the rates agree, \(E_\W\subseteq E_\V\) and all relevant
coordinates vanish on \(K_\W\). Thus \(K_\W\subseteq H_\V(\Pol)\).
A nonempty face gives (iii) by \eqref{eq:slope}. Conversely, if \(\sigma(\W)<\sigma\),
choose \(m\) with \(F_\W(m)/m<\sigma\). As in the proof of
Theorem~\ref{thm:joint}, a nonempty finite \(Q\subseteq\Pol\)
suffices to give \(F_{\V[Q]}(m)=F_\W(m)\). The finite estimate in
Theorem~\ref{thm:density}, divided by the excess and passed to the
limit, bounds \(x_Q\) away from zero on \(E_\V\). Thus (iii)
fails by Proposition~\ref{prop:slopes}. In particular, a loss
of rate always has a finite witness.

For any \(x\in\D_\V\) and nonnegative weights \(w\) of finite support,
the compact score formula gives \(p_\V(w)\ge\sigma-w\cdot x\).
If \(x\in H_\V(\Pol)\), then
\[
    p_\V(hc+Te_Q)\ge \sigma-hc\cdot x
                       \qquad(Q\subseteq\Pol,\ Q\in\Fam).
\]
For nonempty \(\Pol\), take the infimum in \eqref{eq:enforce}
and then the slope at zero. We get \(a_\W(c)\le c\cdot x\),
so \(x\in\D_\W\) by Proposition~\ref{prop:slopes}. This proves
\eqref{eq:loc} by upward closure, also clear for empty \(\Pol\).

The claimed supremum is at most the face minimum by evaluation
on the face. For the converse fix \(u\) below that minimum.
The compact set \(K_\V\cap\{c\cdot x\le u\}\) misses the face.
If nonempty, it is excluded by finitely many of the required
zero coordinates. Take \(Q\) to be the union of their index families.
By \eqref{eq:monotone}, \(x_Q\) has a strictly positive minimum on
this compact set. For large \(T\), \(c\cdot x+Tx_Q>u\) everywhere
on \(K_\V\). If the set was empty take \(T=0\).
This proves the reverse inequality by \eqref{eq:slope}.
\end{proof}

\subsection{Reading the entire theory of a core}
For \(x\in Y\) set \(Z(x)=\{f\in\mathcal T:x_f=0\}\).
Order minimality of a point means that no distinct point of the set
is coordinatewise smaller or equal. This differs from extremality
in a convex set.

\begin{theorem}[Core faces]\label{thm:faces}
The assignment
\begin{equation}\label{eq:faces}
            \C\longmapsto H_\V(\Id(\C))
\end{equation}
is a bijection between \(\Core(\V)\) and the inclusion-minimal
nonempty faces \emph{of the form} \(H_\V(\Pol)\).
Distinct core faces are disjoint, and every point of the face of
\(\C\) has zero set \(\Id(\C)\). The closed sets of the containment
topology correspond to the collections of core faces contained in
a specified \(H_\V(\Pol)\).

Each core face contains an order-minimal extreme point of \(\D_\V\)
realized as a limit of profiles of graded models in that core.
All core theories are determined by the zero versus positive
answers for \(a_\V(e_Q)\) over finite families.
\end{theorem}
\begin{proof}
Given \(x\in\D_\V\), take \(y\in K_\V\) with \(y\le x\).
Then \(Z(x)\subseteq Z(y)\) and \(y\in H_\V(Z(y))\) by
\eqref{eq:monotone}. Thus \(\V[Z(x)]\) has rate \(\sigma\).
If \(x\) belongs to the face of a core \(\C\), this class is
contained in \(\C\), so it equals \(\C\). Hence \(Z(x)=\Id(\C)\).
If the face meets \(H_\V(\Pol)\), then \(\Pol\subseteq\Id(\C)\)
and the entire core face is contained there. This proves minimality
and disjointness. Conversely every nonempty \(H_\V(\Pol)\) contains
the face of a core inside \(\V[\Pol]\), by
Proposition~\ref{prop:top} and Theorem~\ref{thm:localization}.
The topology follows from the same containment test.

Inside a given core face take a minimal nonempty compact face of
\(\D_\V\) that is downward closed relative to \(\D_\V\).
Such a face exists by intersections of chains, since the initial
face has this property. Minimizing any one coordinate on it gives
another such face. By minimality all coordinates are constant, so
it is a singleton \(\{x\}\). Thus \(x\) is both order-minimal and extreme.
By \eqref{eq:loc} we have \(x\in\D_\C\), hence \(x\in K_\C\)
by order minimality, since \(\D_\C\subseteq\D_\V\).
It is extreme in \(K_\C\), so it lies in \(E_\C\) by the converse
to the Krein--Milman theorem for compact sets \cite{Phelps}.
On passing realizing models to their length gradings, all ranks
can only decrease. Each cluster point of the graded profiles still belongs to
\(E_\C\) and is at most \(x\), so it equals \(x\). By compactness
the graded net converges to \(x\). This proves the graded realization.

Finally, the core theories are precisely the maximal collections
\(\Pol\) satisfying (iii) of Theorem~\ref{thm:localization}.
Indeed each feasible collection is contained in the theory of a
core, and no core theory admits a proper feasible enlargement.
This determination uses no decision procedure for the zero tests.
\end{proof}

\section{The stationary representation}\label{sec:records}
The convex construction uses all values of each test. We now ask
what one output direction can detect if we allow more operations
after an evaluation. We use the compact truth-value space \(\Cls\)
of Lemma~\ref{lem:compact}, with both positive and negative tests.

\subsection{A record from one functional}
Let \(G\) be a finite-dimensional positively graded algebra generated by \(G_1\). Take a nonzero
functional \(\phi\) on an occupied \(G_d\), \(d>1\), extended by zero
elsewhere. A context \(C[-]\) is a word with one distinguished leaf
and fixed inputs from \(G\) at the other leaves. Include the context
consisting of the hole alone. Set
\[
  J_\phi=\{x\in G:\phi(C[x])=0\ \text{for all contexts }C[-]\}.
\]
This is the largest ideal contained in \(\ker\phi\). Indeed contexts
compose, and every ideal in that kernel is killed by all these tests.
This is the context quotient construction of
\cite[Lemma 3.1]{LiProfiles} for one functional. The ideal is
graded, since a context with homogeneous fixed inputs tests
at most one degree. It contains all components above \(d\), and
\(J_\phi\cap G_d=\ker(\phi|_{G_d})\).
Let \(\Rec(\phi)\) be the smallest identity class containing
\(G/J_\phi\). Since \(I_f(G)\) is the span of the values of \(f\)
in all contexts,
\begin{equation}\label{eq:record}
  f\in\Id(\Rec(\phi))
   \ \Longleftrightarrow\ D_f(G)\subseteq J_\phi
   \ \Longleftrightarrow\ \phi(I_f(G))=0 .
\end{equation}

\begin{corollary}[A single high degree]\label{cor:read}
Take graded models optimal in rate in a critical class \(\C\).
Fix \(\delta>0\) and finitely many tests. Eventually every nonzero
functional on every occupied \(G_d\) with \(d\ge2^{\delta B}\)
records the correct truth values of all these tests.
\end{corollary}
\begin{proof}
The identities of \(\C\) hold in all quotients. For each remaining
test \(f\), Corollary~\ref{cor:ideal} gives excess \(o(B)\)
in \(G/I_f(G)\). Its last degree is at most \(r^{o(B)}\), so
\(G_d\subseteq I_f(G)\) throughout the specified range.
Apply \eqref{eq:record} and take the largest of the finitely many
thresholds.
\end{proof}

\subsection{The shift and a terminal bound}
Choose any ordered homogeneous basis as in Section~\ref{sec:rigid}.
If \(\phi_j\) denotes the dual coordinate at position \(j\), record
the finite word with letters
\[
   (\Rec_j,g_j)=\big(\Rec(\phi_j),\log_2(d_j/d_{j-1})\big)
                    \in \Cls\times[0,R],\qquad 1\le j\le b .
\]
Call these words actual words. Use \emph{all} such graded algebras
and ordered bases over the fixed field and signature.

In the two-sided product of the alphabet, take the closed subshift
of sequences for which every finite block belongs to the closure of
the corresponding actual blocks. Adjoin the constant sequence
\((\mathcal O,0)\), where \(\mathcal O\) is the class with all
operations zero. The resulting compact shift \(X\) is independent
of the identity list. Write \(T\) for the left shift and put
\[
     X_\V=\{x\in X:\Rec_j(x)\subseteq\V\text{ for all }j\in\mathbb Z\}.
\]
This is a closed invariant set. Membership in \(X_\V\) does not
require approximation by actual words from \(\V\) itself.

\begin{lemma}[Control by the last record]\label{lem:terminal}
For any interval \((i,j]\) in an actual word or in \(X\),
\begin{equation}\label{eq:end}
                    \sum_{a=i+1}^j g_a\le F_{\Rec_j}(j-i).
\end{equation}
In an actual word let \(e\) be the number of distinct degrees
among the positions \(a\) in this interval with
\(\Rec_a\not\subseteq\Rec_j\). Then the right side may be
replaced by \(F_{\Rec_j}(j-i-e)\).
\end{lemma}
\begin{proof}
In \(G/J_{\phi_j}\) use the images of \(G_1\) and the first \(i\)
directions as generators. All directions after \(j\) are killed,
including those of degree \(d_j\) after that position. Degree
\(d_j\) survives, so the length is at least \(d_j/d_i\).

For each failed inclusion choose an identity \(f\) of \(\Rec_j\)
which fails in \(\Rec_a\). By \eqref{eq:record},
\(I_f(G)\subseteq J_{\phi_j}\), but it contains a homogeneous
vector with nonzero \(a\)-coordinate. Project onto the interval
along the prefix and suffix. These projected vectors, one for
each affected degree, are independent by grading. They give
\(e\) independent relations modulo the new generators, since
the suffix already vanishes. This proves the stronger inequality.
The weak inequality passes to limits by upper semicontinuity of
\(F_{\Rec_j}(j-i)\). It holds trivially at the added zero sequence.
\end{proof}

\subsection{Controlling changes of theory}
A degree can have many basis directions. A bound on affected
degrees alone therefore does not bound the number of failed
inclusions. The next estimate accounts for all repetitions.

\begin{lemma}\label{lem:order}
Let \(\sigma=\sigma(\V)>0\). For a block in \(X_\V\) indexed
from \(1\) to \(n\) write
\[
 S_n=\sum_{j=1}^n g_j,\quad
 N_n=\#\{j:1\le j\le n,\ \Rec_j\not\subseteq\Rec_n\},\quad
 \Delta_n=\sigma n+\omega_\V(n)-S_n .
\]
Here \(\omega_\V(n)\) denotes the scalar error bound in
Theorem~\ref{thm:rigid}. For every \(\eps>0\) choose \(C_\eps\ge0\)
with \(F_\V(b)\le(\sigma+\eps)b+C_\eps\) for all \(b\).
Then \(\Delta_n\ge0\) and
\begin{equation}\label{eq:order}
  (\sigma+\eps)N_n\le\eps n+C_\eps+
          \left(1+\frac{R+C_\eps}{\sigma}\right)\Delta_n .
\end{equation}
In particular \(N_n/n\to0\) whenever \(S_n/n\to\sigma\).
For random blocks the same implication holds for expectations.
\end{lemma}
\begin{proof}
Consider first any actual block with
\(F_{\Rec_a}(b)\le F_\V(b)\) at every position and for \(0\le b\le n\).
The stronger terminal bound gives
\[
          S_n\le F_\V(n-e)\le\sigma(n-e)+\omega_\V(n).
\]
Thus \(\sigma e\le\Delta_n\). Delete the complete runs in this
block of the \(e\) affected degrees. Their gain is at most \(eR\),
because only the first occurrence of a degree can contribute a
positive gain. At least \(N_n\) positions disappear. Apply
\eqref{eq:end} to the at most \(e+1\) remaining intervals to get
\[
 S_n\le eR+(\sigma+\eps)(n-N_n)+(e+1)C_\eps.
\]
Substitute the bound on \(e\) to obtain \eqref{eq:order}.

At a limit block in \(X_\V\), impose at each position the finitely
many identity tests for \(\V\) through \(r^n\) given by the bases in
Lemma~\ref{lem:compact}. Actual approximants then satisfy the required
bounds on \(F_{\Rec_a}\). Noninclusion is open, so \(N_n\) is lower
semicontinuous. Since \(S_n\) is continuous, the inequalities pass
to the limit. For the separately added sequence \(S_n=N_n=0\).
Divide by \(n\), use \(\omega_\V(n)=o(n)\), and then let \(\eps\downarrow0\).
The same steps apply after taking expectations.
\end{proof}

\subsection{Maximizing measures}
We use regular Borel probabilities. On a compact Hausdorff space
these form a weak-star compact set by the Riesz representation and
Banach--Alaoglu theorems. Each gives full mass to its support.
Indeed, every compact subset of the complement has a finite cover
by null open sets, and regularity applies. Let
\(\mathcal M(X_\V)\) be the invariant probabilities on \(X_\V\).
The gain \(g=g_0\) at time zero is continuous.

\begin{theorem}[Stationary representation]\label{thm:stationary}
For every class \(\V\),
\begin{equation}\label{eq:variational}
          \sigma(\V)=\max_{\mu\in\mathcal M(X_\V)}\int g\,d\mu .
\end{equation}
At positive rate the following assertions hold.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
\item On the support of every maximizing probability, each trajectory
has constant class record. This does not assert that the gains are constant.
\item The set \(\mathfrak A(\V)\) of records occurring on these
supports is compact. Each \(\U\in\mathfrak A(\V)\) has the same
rate as \(\V\) and admits an ergodic maximizing probability supported
on trajectories with constant record \(\U\).
\item The inclusion-minimal elements of \(\mathfrak A(\V)\) are
exactly \(\Core(\V)\). In particular \(\V\) is critical if and
only if every maximizing probability records \(\V\) itself at all
times almost surely.
\end{enumerate}
\end{theorem}
\begin{proof}
\emph{The variational identity.}
Integrating \eqref{eq:end} gives \(n\int g\,d\mu\le F_\V(n)\).
At rate zero the added sequence gives equality in \eqref{eq:variational}.
For positive rate take graded models optimal in rate. Pad each
actual word of length \(B\) by zero letters on both sides and
average the \(B\) point masses obtained by moving each position to
the origin. Work first in the full compact product. A weak-star
cluster point exists, using a subnet if necessary. It is invariant
since shifting changes the integral of a continuous function by at
most twice its supremum norm divided by \(B\).

All labels lie below \(\V\), a closed condition. For a fixed finite
window, the open set of blocks outside the closure of actual blocks
has empirical mass tending to zero, since only positions near the
ends contribute. The limit gives that open set mass zero, by testing
continuous minorants of its indicator and using regularity. Thus
the support lies in \(X_\V\). The empirical mean of \(g\) is
\(\log_2 L/B\) by telescoping, proving attainment.

\smallskip
\noindent\emph{Constancy on each trajectory.}
For a maximizing \(\mu\) and a fixed test \(f\), write
\(Z_j=\mathbf1_{\{f\in\Id(\Rec_j)\}}\). The event \(Z_a=0,Z_n=1\)
implies \(\Rec_a\not\subseteq\Rec_n\). Its probability equals that
of \(Z_a=1,Z_n=0\) since the two marginals agree.
Since \(\mathbb E_\mu S_n=n\sigma(\V)\),
Lemma~\ref{lem:order} gives \(\mathbb E_\mu N_n=o(n)\).
Comparing each adjacent pair with \(Z_n\) yields
\[
\begin{aligned}
 (n-1)\Pr_\mu(Z_0\ne Z_1)
 &\le 2\sum_{a=1}^n\Pr_\mu(Z_a\ne Z_n)\\
 &=4\sum_{a=1}^n\Pr_\mu(Z_a=0,Z_n=1)
 \le 4\mathbb E_\mu N_n .
\end{aligned}
\]
Divide by \(n-1\) and let \(n\) tend to infinity.
Each disagreement at adjacent times is open and hence disjoint
from the support. This proves constancy for all tests simultaneously,
without a countability assumption on the field.

\smallskip
\noindent\emph{Isolating one class record.}
Suppose \(\U\) occurs on the support of a maximizing measure.
For any clopen neighborhood \(H\) of \(\U\) the event
\(\Rec_0\in H\) has positive mass and is invariant on that support.
Its normalized restriction is maximizing, since the complementary
conditional mean cannot exceed the maximum. Finite intersections
of such neighborhoods are again clopen neighborhoods. By compactness
of the maximizing measures there is one assigning mass one to every
such event. Its support has constant record \(\U\) by the separating
truth-value tests. It belongs to \(\mathcal M(X_\U)\), giving
\(\sigma(\U)=\sigma(\V)\) by \eqref{eq:variational} and inclusion.

Let \(\pi=\Rec_0\) and let \(M_*\) denote the compact set of
maximizing measures. By the preceding argument,
\[
 \mathfrak A(\V)=\{\U\in\Cls:\delta_\U\in \pi_*M_*\}.
\]
Indeed, if the time-zero law is a point mass, continuity and
constancy put that record on the entire support.
Both the pushforward and the Dirac map are weak-star continuous,
so \(\mathfrak A(\V)\) is compact. For a fixed
record the set of such measures is compact and convex. An extreme
point exists by Krein--Milman and is ergodic, since any invariant
event of intermediate measure would split it into two maximizing
probabilities supported on the same record.

\smallskip
\noindent\emph{Minimality.}
Every core \(\C\) has a maximizing measure on \(X_\C\), which is
also maximizing on \(X_\V\). Its support records have rate
\(\sigma(\C)\) and lie below \(\C\), so they equal \(\C\).
Conversely every \(\U\in\mathfrak A(\V)\) contains a core by
Proposition~\ref{prop:top}. This proves (iii).
\end{proof}

Combining Theorems~\ref{thm:faces} and~\ref{thm:stationary}, the
core face belonging to a minimal support record \(\U\) is precisely
\(H_\V(\Id(\U))\). In the containment topology on these minimal records, the closed
condition specified by \(\Pol\) is that every test in \(\Pol\) vanishes in the core.

\subsection{Recovering the ranks from a stationary process}\label{sec:bridge}

A value line may project nontrivially onto several basis directions.
To count it just once we record the increase in \emph{prefix} rank.
In an actual word let \(\pi_j\) retain just the first \(j\)
directions above degree one, with \(\pi_0=0\). Append to letter \(j\)
the vector
\[
 h_{j,Q}=\dim\pi_j D_Q(G)-\dim\pi_{j-1}D_Q(G)\in\{0,1\},
                 \qquad Q\in\Fam .
\]
Take block closures using all actual words with these additional
coordinates, and give the added zero sequence zero increments.
Then require \(\Rec_j\subseteq\V\) at every time. This compact
shift \(\widehat X_\V\) projects into \(X_\V\).
Write \(h=(h_{0,Q})_{Q\in\Fam}\), integrating coordinatewise.

\begin{proposition}[Joint realization]\label{prop:bridge}
For every nonnegative finitely supported \(c\),
\begin{equation}\label{eq:jointvar}
 p_\V(c)=\max_{\mu\in\mathcal M(\widehat X_\V)}
                  \int(g-c\cdot h)\,d\mu .
\end{equation}
At positive rate,
\begin{equation}\label{eq:up}
 \D_\V=\uparrow\left\{\int h\,d\mu:
       \mu\in\mathcal M(\widehat X_\V),\quad
       \int g\,d\mu=\sigma(\V)\right\}.
\end{equation}
Every order-minimal extreme point \(x\) of \(\D_\V\) on the face
of a core \(\C\) is the mean of \(h\) for an ergodic maximizing
measure for \(g\) with record \(\C\) throughout its support.
\end{proposition}
\begin{proof}
In an actual block \((i,j]\) take the quotient by \(J_{\phi_j}\)
and use the image of \(U=\bigoplus_{u\le d_i}G_u\) as generators.
The excess is at most \(j-i\) and the length at least \(d_j/d_i\).
For \(D=D_Q(G)\), the rank in this model is at most
\(\dim\pi_j D-\dim\pi_i D\). Indeed, the map to the vector space
\(G/(J_{\phi_j}+U)\) kills the suffix after \(j\), so the image
of \(\pi_j D\) has dimension equal to the rank in question.
Its kernel on \(\pi_j D\) contains \(\pi_j(D\cap U)\), which
projects onto \(\pi_i D\) since \(D\) is graded and \(U\)
contains the whole degree \(d_i\). Thus
\[
 \sum_{a=i+1}^{j}(g_a-c\cdot h_a)\le P_{\Rec_j}(j-i,c).
\]
At a fixed budget the bound is upper semicontinuous in the record
as in Lemma~\ref{lem:compact}, since graded maximizers suffice.
Thus it passes to the closure. Integrate and use
Theorem~\ref{thm:joint} for the upper bound in~\eqref{eq:jointvar}.

If \(p_\V(c)>0\), graded maximizers at budget \(B\) have actual
excess \(b\) with \(b/B\to1\), since \(P_\V(B,c)=P_\V(b,c)\).
Average the translates of each enriched word as in
Theorem~\ref{thm:stationary}, dividing by \(b\). The gains and
ranks telescope, so any weak-star cluster point attains the
required mean. For \(p_\V(c)=0\) use the zero sequence.

The set of mean vectors in braces in~\eqref{eq:up} is compact
and convex. Apply the slice argument of
Proposition~\ref{prop:slopes} to the compact set of pairs
\((\int h\,d\mu,\int g\,d\mu)\) in~\eqref{eq:jointvar}.
The minimum of \(c\cdot x\) on these mean vectors is \(a_\V(c)\).
The same finite-coordinate separation proves~\eqref{eq:up}.

Now \(x\in\D_\C\subseteq\D_\V\) by localization. Apply
\eqref{eq:up} to \(\C\). Order minimality forces the realizing
mean below \(x\) to equal \(x\). The maximizing measures on
\(\widehat X_\C\) with this mean form a nonempty compact face
of the invariant probabilities. Indeed in any nontrivial convex
decomposition both measures still maximize \(g\), and their means
belong to \(\D_\C\subseteq\D_\V\), so extremality forces both
means to equal \(x\).
An extreme point is ergodic. Its projection is maximizing on
\(X_\C\), so Theorem~\ref{thm:stationary} gives the stated record.
\end{proof}

\section{Binary examples}\label{sec:examples}
We use binary operations \(\alpha,\beta\). Only the last example
requires an infinite field. For a finite word \(w=w_1\cdots w_B\) in these two
symbols, let \(A(w)\) have basis \(e_0,\ldots,e_B\), with only
\[
                w_i(e_{i-1},e_{i-1})=e_i,\qquad 1\le i\le B ,
\]
nonzero on basis pairs. It is graded by \(\deg e_i=2^i\).
It has excess \(B\) and length \(2^B\) on \(Ke_0\).
For a family of algebras, its generated class means the class
defined by their common multilinear identities.

\begin{lemma}[Chains at the binary maximum]\label{lem:chain}
Any class of binary operations of rate one contains, for every
\(m\ge1\), a graded algebra on lines \(Kz_0,\ldots,Kz_m\)
with possible nonzero products only of the form
\[
              \gamma(z_{j-1},z_{j-1})=c_{j,\gamma}z_j .
\]
At each step some coefficient is nonzero.
\end{lemma}
\begin{proof}
The infimum formula gives \(M(m+1)=2^{m+1}\).
In a graded maximizer choose a nonzero word with \(2^{m+1}\)
leaves on the first piece. Along any path the degrees of the
internal vertices are distinct and above one. Thus the height is
at most \(m+1\), forcing a perfect binary tree of that height. The degrees \(2,4,\ldots,2^{m+1}\) on one path exhaust
the excess. Each is a line. Their sum is a subalgebra, and unequal
powers of two cannot add to a power of two. The tree provides a
nonzero product at each step.
\end{proof}

A consecutive segment of such a chain is obtained by starting at
the desired line and quotienting out the lines beyond the segment.
These operations preserve all identities.

\begin{example}[Two separate choices]\label{ex:two}
Let \(\V\) be the class in the introduction. Its cores are exactly
the classes generated by all \(A(\alpha^m)\) and by all \(A(\beta^m)\),
respectively. Indeed in a chain of at least two steps every nonzero
choice of operations on two consecutive steps must agree, by the
mixed zero identities. Each step thus has just one possible operation
and the same one throughout. Rescaling the basis recursively makes
each nonzero coefficient one. Every rate-one subclass contains
arbitrarily long chains of one of these two kinds and hence all
their finite segments. In the class generated by one kind the
other product vanishes, so the same argument proves its criticality.
\end{example}

\Needspace{11\baselineskip}
Write \(x_\alpha,x_\beta\) for the singleton rank coordinates of
the two basic products. In any generated model the products span
modulo the generators. Hence \(x_{\{\alpha,\beta\}}=1\) and
\(x_\alpha+x_\beta\ge1\) on \(\D_\V\). The two chains realize
\((1,0)\) and \((0,1)\). Convexity and upward closure therefore
give exactly the triangle
\[
          \{(u,v)\in[0,1]^2:u+v\ge1\}
\]
in the singleton projection. Both singleton slopes vanish, whereas
the joint slope is one. The two core faces project to the two
respective endpoints of the lower edge. A convex combination
with positive weights of maximizing measures from the two cores
exhibits both records on one support. Each trajectory still has
only one record.

\begin{example}[A sharp density gap inside a core]\label{ex:periodic}
Fix \(q\ge2\). Let \(\C_q\) be generated by \(A(w)\) for all finite
blocks of the periodic sequence with period \(\alpha^{q-1}\beta\).
Then \(\C_q\) is critical of rate one. For the test \(\beta=0\),
the ideal density is one along every sequence optimal in rate,
but the least limiting density of values is exactly \(1/q\).
More precisely, for \(\lambda\ge0\),
\begin{equation}\label{eq:example}
             p_{\C_q}(\lambda e_{\{\beta\}})
                 =\max\{0,1-\lambda/q\}.
\end{equation}
\end{example}
\begin{proof}
A word \(v\) in the two operation symbols defines a multilinear
test by applying its operations in succession along a left comb,
using a fresh right input at each step. In \(A(w)\) a nonzero
basis evaluation of this comb requires \(v\) to occur consecutively
in \(w\). Conversely such an occurrence supplies an evaluation.
In particular every comb of \(q\) steps with other than one
\(\beta\) is an identity of \(\C_q\).

The defining chains give rate one. In any rate-one subclass use
Lemma~\ref{lem:chain} with \(m\ge q\). Every choice of a supported
operation at each step yields a nonzero comb on each window of
\(q\) steps. Changing just one symbol in a window cannot preserve
the count of one \(\beta\). Thus each step has exactly one supported
operation. Consecutive windows have the same count, so the symbols
at distance \(q\) agree. Rescale the basis as before. Every segment of length
\(N+q-1\) contains each possible block of length \(N\). Taking
subquotients gives all the defining chains, proving criticality.

In \(\W=\C_q[\beta]\) every word of height at least \(q\) vanishes.
Indeed any path of \(q\) consecutive \(\alpha\)'s, with either
orientation at each vertex, gives a zero comb in every defining
chain. Substitute arbitrary subtrees in its side slots and at its
bottom. Words using \(\beta\) vanish in \(\W\) directly. The general binary bound
and the pure \(\alpha\) prefixes therefore give
\[
  M_\W(b)=2^{\min\{b,q-1\}}.
\]
In particular the rate is zero. For every \(m\ge q\) we have
\(\rho_m=(q-1)/m\) and \(C_m=(q-1)(1-\rho_m)\), so the lower
bound in~\eqref{eq:positive} is exactly \(1/q\). Corollary~\ref{cor:ideal}
gives the ideal assertion. Theorem~\ref{thm:density} gives
\[
              \log_2 L\le q s_\beta+q-1,\qquad \log_2 L\le B .
\]
In fact for every allowance \(B\) and every \(\lambda\ge0\),
\begin{equation}\label{eq:finiteperiod}
 P_{\C_q}(B,\lambda e_{\{\beta\}})
   =\max_{a\in\{0,\ldots,B\}}\bigl(a-\lambda\lfloor a/q\rfloor\bigr).
\end{equation}
For a model of rank \(s=s_\beta\) take \(a=\min\{B,qs+q-1\}\).
Then \(\log_2 L\le a\) and \(\lfloor a/q\rfloor\le s\), giving
the upper bound. Conversely, the length-\(a\) prefix starting at the
first \(\alpha\) of a period gives a chain of excess \(a\), log length
\(a\) and exactly \(\lfloor a/q\rfloor\) independent \(\beta\)-values.
Use a zero-product line for \(a=0\). After division by \(B\) the
rounding error is at most \(\lambda/B\). This proves
\eqref{eq:example}, and Proposition~\ref{prop:slopes} gives the
least limiting density.
\end{proof}

For instance, on \(A((\alpha^2\beta)^4)\) the twelve new directions
give length \(4096\). The four values at steps \(3,6,9,12\)
span the \(\beta\)-value space. Their ideal contains all ten
directions from step \(3\) onward. With \(m\) periods these two
dimensions become \(m\) and \(3m-2\), respectively.

\begin{example}[Why minimality and the choice of topology matter]\label{ex:line}
Let \(K\) be infinite. For \(p=[a:b]\in\mathbb P^1(K)\) write
\(A_p(m)\) for the chain with \(m\) steps and coefficients
\((a,b)\) at every step. A different representative gives an
isomorphic chain by rescaling the lines successively. Let
\(\C_p\) be the class generated by these chains and \(\V\) the
class generated by all of them as \(p\) varies. Then the cores are
exactly the \(\C_p\). Their containment topology is cofinite,
whereas their truth-value topology is discrete. Moreover, \(\V\)
itself is a maximizing support record, although it is not a core.
\end{example}
\begin{proof}
All these classes have rate one. The identity
\[
             \alpha(\beta(x,y),z)=\beta(\alpha(x,y),z)
\]
holds in the defining chains by evaluation on basis elements.
In any chain from Lemma~\ref{lem:chain} this identity makes
successive nonzero coefficient pairs proportional. Indeed, on
\(x=y=z_{i-1}\), \(z=z_i\) it reads \(b_i a_{i+1}=a_i b_{i+1}\)
for the coefficient pairs \((a_i,b_i)\). Rescaling
therefore gives \(A_p(m)\) for some \(p\).

For an identity subclass \(\W\subseteq\V\) put
\(T_m=\{p:A_p(m)\in\W\}\). In a degree-\(d\) test on basis
inputs every output coordinate is a homogeneous polynomial
in \(a,b\) of degree \(d-1\). Hence \(T_m\) is finite or the
whole line. These sets decrease with \(m\), by truncation.
If \(\W\) has rate one, they are all nonempty, so their
intersection is nonempty. Thus \(\W\) contains some \(\C_p\).
The identity \(b\alpha-a\beta=0\) singles out \(\C_p\) among
these classes. This gives incomparability, hence criticality
and the asserted list. In detail, every same-rate subclass of
\(\C_p\) contains some \(\C_{p'}\), forcing \(p'=p\).

The closed set \(Z_\V(\W)\) corresponds to \(\bigcap_m T_m\).
Conversely every finite set is closed by Proposition~\ref{prop:top}.
The same separating identities make every singleton open in the
truth-value topology. Finally, a test failing in \(\V\) fails on
a particular chain at some parameter. A nonzero output polynomial
then shows it fails for all but finitely many parameters.
Thus every basic truth-value neighborhood of \(\V\) contains
some \(\C_p\). The compact record set in Theorem~\ref{thm:stationary}
is closed in \(\Cls\) and contains all the cores, hence also \(\V\).
Thus compactness of the full record set in the truth-value
topology need not pass to its minimal elements. In contrast,
the containment topology on those elements is compact but
not Hausdorff in this example.
\end{proof}

\Needspace{37\baselineskip}
\pdfbookmark[1]{Funding and AI use declaration}{declarations}
\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\medskip
\pdfbookmark[1]{References}{bibliography}

\end{document}